\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An Auerbach basis for C([0,1]) with the supremum norm},
  pdfauthor={Maxim Cucimacra}
}
\newtheorem*{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\osc}{osc}
\begin{document}
\title{An Auerbach basis for \texorpdfstring{$C([0,1])$}{C([0,1])} with the supremum norm}
\author{Maxim Cucimacra}
\thanks{\href{mailto:maxim.cucimacra@gmail.com}{\texttt{maxim.cucimacra@gmail.com}}}
\date{}

\begin{abstract}
We construct a complete and total Auerbach system in the real space
$C([0,1])$ with its usual norm. Every coordinate functional is a finite
linear combination of point evaluations. The two ingredients are the Haar
system on sequences and a devil's staircase. The theorem has also been
verified in Lean~4.
\end{abstract}
\maketitle

\begin{theorem}
There are sequences $(u_i)$ in $X=C([0,1],\R)$ and $(\mu_i)$ in $X^*$
such that
\[
  \norm{u_i}_\infty=\norm{\mu_i}=1,\qquad
  \mu_i(u_j)=\delta_{ij},\qquad
  \overline{\spanop}\{u_i\}=X,\qquad \bigcap_i\ker\mu_i=\{0\}.
\]
Moreover each $\mu_i$ is a finite linear combination of point evaluations.
\end{theorem}

Such a system is called an \emph{Auerbach basis}. Thus \emph{basis} is
meant in the sense of Markushevich, and we do not claim that $(u_i)$ is a
Schauder basis. The norms cannot be improved, since
$1=\mu_i(u_i)\leq\norm{\mu_i}\norm{u_i}$ for any biorthogonal system.

Every separable Banach space has, for each $\varepsilon>0$, a complete
and total biorthogonal system with $\norm{x_i}\norm{f_i}\leq1+\varepsilon$
by a theorem of Pe\l czy\'nski \cite{pelczynski}. One cannot take
$\varepsilon=0$ in general. Indeed there are equivalent norms on $c_0$,
and also on $C([0,1])$, for which there is no Auerbach basis
\cite{preprint}. What happens for the \emph{usual} norm on $C([0,1])$
was left open there \cite[Remark~5.1]{preprint}. The question is older,
see \cite[Problem~113]{gmz} and \cite{tselishchev}. The theorem answers
it affirmatively. Bogucki \cite{bogucki} had constructed Auerbach bases
of $C(K)$ for countable compact metric $K$.

\subsection*{The idea}
Suppose we know a function at $a$ and $b$ and insert the midpoint $m$.
The usual tent function has norm one, but its coefficient functional
$\delta_m-\frac12(\delta_a+\delta_b)$ has norm two. Here $\delta_t$ denotes
evaluation at $t$. We would like to read off the new coefficients from the
\emph{new points only}. For this our functionals have to kill all the old
functions. If the old functions were constant on the new points, then any
functional with coefficient sum zero would do. This is too much to ask. But
we can insert infinitely many points at once, and arrange that the
\emph{even and odd parts} of every old function are constant.

\section{Two ingredients}

\subsection*{The Haar system}
Write $\N_0=\{0,1,\ldots\}$. For each dyadic block
$D=\{j2^k,\ldots,(j+1)2^k-1\}$, $j\geq0$, $k\geq1$, put
\[
  h_D=\mathbf1_{D_{\rm left}}-\mathbf1_{D_{\rm right}},
  \qquad
  \lambda_D(x)=\frac{1}{|D|}\sum_{s\in D}h_D(s)x_s,
\]
where $D_{\rm left}$ and $D_{\rm right}$ are the two halves of $D$. Clearly
$\abs{\lambda_D(x)}\leq\sup_s\abs{x_s}$, and $\lambda_D$ kills constants.

\begin{lemma}\label{lem:haar}
The pairs $(h_D,\lambda_D)$ form an Auerbach basis of $c_0(\N_0)$.
\end{lemma}

\begin{proof}
Two distinct blocks are disjoint or one lies in one half of the other.
Hence $\lambda_D(h_E)=\delta_{DE}$. Let $B_k=\{0,\ldots,2^k-1\}$. The
$2^k-1$ functions $h_D$ with $D\subseteq B_k$ are therefore a basis of the
functions on $B_k$ with sum zero. If all $\lambda_D$ kill $x\in c_0(\N_0)$,
then $x$ is constant on every $B_k$, and thus $x=0$. For $s\in B_k$ the
function $e_s-2^{-k}\mathbf1_{B_k}$ has sum zero, so $e_s$ has distance at
most $2^{-k}$ from the span of the $h_D$. Now let $k\to\infty$.
\end{proof}

\subsection*{The staircase}
Consider the points
\[
   s_i=\frac12+\frac{i}{2(1+\abs i)}\qquad(i\in\mathbb Z),
\]
which increase from $0$ to $1$. In particular $s_{-1}=\frac14$,
$s_0=\frac12$, $s_1=\frac34$, and $s_{k+1}-s_k\leq\frac14$ for all $k$. Let
$\alpha_k$ be the increasing affine map from $[0,1]$ onto $[s_k,s_{k+1}]$.
Let $\theta\colon[0,1]\to[0,1]$ be the continuous function with
\[
  \theta=0\text{ on }[0,\tfrac14],\qquad
  \theta\circ\alpha_{-1}=\tfrac12\theta,\qquad
  \theta\circ\alpha_0=\tfrac12+\tfrac12\theta,\qquad
  \theta=1\text{ on }[\tfrac34,1].
\]
It exists and is unique by the contraction principle, applied to the
continuous $g\colon[0,1]\to[0,1]$ with $g(0)=0$ and $g(1)=1$. This is a
Cantor function.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=9.5cm,y=3.2cm]
\draw[gray!60] (0,0) -- (1,0);
\foreach \x in {0.08333,0.125,0.16667,0.25,0.5,0.75,0.83333,0.875}
  \draw[gray!60,dotted] (\x,0) -- (\x,1);
\foreach \x in {0.1,0.125,0.16667,0.25,0.5,0.75,0.83333,0.875,0.9}
  \draw (\x,0) -- (\x,-0.03);
\draw[line width=0.8pt] (0.00000,0.00000) -- (0.25000,0.00000) -- (0.31250,0.00000) -- (0.32812,0.00000) -- (0.33203,0.00000) -- (0.33301,0.00000) -- (0.33398,0.03125) -- (0.33496,0.06250) -- (0.33594,0.06250) -- (0.33691,0.06250) -- (0.33789,0.09375) -- (0.33887,0.12500) -- (0.33984,0.12500) -- (0.34375,0.12500) -- (0.34766,0.12500) -- (0.34863,0.12500) -- (0.34961,0.15625) -- (0.35059,0.18750) -- (0.35156,0.18750) -- (0.35254,0.18750) -- (0.35352,0.21875) -- (0.35449,0.25000) -- (0.35547,0.25000) -- (0.35938,0.25000) -- (0.37500,0.25000) -- (0.39062,0.25000) -- (0.39453,0.25000) -- (0.39551,0.25000) -- (0.39648,0.28125) -- (0.39746,0.31250) -- (0.39844,0.31250) -- (0.39941,0.31250) -- (0.40039,0.34375) -- (0.40137,0.37500) -- (0.40234,0.37500) -- (0.40625,0.37500) -- (0.41016,0.37500) -- (0.41113,0.37500) -- (0.41211,0.40625) -- (0.41309,0.43750) -- (0.41406,0.43750) -- (0.41504,0.43750) -- (0.41602,0.46875) -- (0.41699,0.50000) -- (0.41797,0.50000) -- (0.42188,0.50000) -- (0.43750,0.50000) -- (0.50000,0.50000) -- (0.56250,0.50000) -- (0.57812,0.50000) -- (0.58203,0.50000) -- (0.58301,0.50000) -- (0.58398,0.53125) -- (0.58496,0.56250) -- (0.58594,0.56250) -- (0.58691,0.56250) -- (0.58789,0.59375) -- (0.58887,0.62500) -- (0.58984,0.62500) -- (0.59375,0.62500) -- (0.59766,0.62500) -- (0.59863,0.62500) -- (0.59961,0.65625) -- (0.60059,0.68750) -- (0.60156,0.68750) -- (0.60254,0.68750) -- (0.60352,0.71875) -- (0.60449,0.75000) -- (0.60547,0.75000) -- (0.60938,0.75000) -- (0.62500,0.75000) -- (0.64062,0.75000) -- (0.64453,0.75000) -- (0.64551,0.75000) -- (0.64648,0.78125) -- (0.64746,0.81250) -- (0.64844,0.81250) -- (0.64941,0.81250) -- (0.65039,0.84375) -- (0.65137,0.87500) -- (0.65234,0.87500) -- (0.65625,0.87500) -- (0.66016,0.87500) -- (0.66113,0.87500) -- (0.66211,0.90625) -- (0.66309,0.93750) -- (0.66406,0.93750) -- (0.66504,0.93750) -- (0.66602,0.96875) -- (0.66699,1.00000) -- (0.66797,1.00000) -- (0.67188,1.00000) -- (0.68750,1.00000) -- (0.75000,1.00000) -- (1.00000,1.00000);
\node[below] at (0,-0.02) {\small$0$};
\node[below] at (0.16667,-0.02) {\small$s_{-2}$};
\node[below] at (0.25,-0.02) {\small$s_{-1}$};
\node[below] at (0.5,-0.02) {\small$s_0$};
\node[below] at (0.75,-0.02) {\small$s_1$};
\node[below] at (0.83333,-0.02) {\small$s_2$};
\node[below] at (1,-0.02) {\small$1$};
\node[left] at (0,1) {\small$1$};
\draw (0,1) -- (-0.01,1);
\fill (0.5,0.5) circle (1.3pt);
\end{tikzpicture}
\caption{The function $\theta$. On each $[s_k,s_{k+1}]$ it is constant or a
scaled copy of itself.}
\end{figure}

Let $V=\spanop\{1,\theta\}$. These will be the old functions. We only need
two properties of $V$.
\begin{enumerate}
\item[(a)] If $g\in V$, then $g\circ\alpha_k\in V$ for every $k\in\mathbb Z$.
\item[(b)] If $g=p+q\theta$, then
$\frac12\bigl(g(s_j)+g(s_{-j})\bigr)=p+\frac q2$ for all $j\geq0$ and
$\frac12\bigl(g(s_j)-g(s_{-j})\bigr)=\frac q2$ for all $j\geq1$.
\end{enumerate}
The first holds by construction. For the second observe that $\theta(s_i)$ is
$0$, $\frac12$ or $1$ according as $i<0$, $i=0$ or $i>0$. Note also that
$g=g(0)+(g(1)-g(0))\theta$ for $g\in V$. Thus $g$ is determined by its values
at $0$ and $1$ and stays between them.

\section{The construction}

\subsection*{One step}
For a bounded sequence $y=(y_i)_{i\in\mathbb Z}$ let
\[
  y^+_j=\tfrac12(y_j+y_{-j}),\qquad
  y^-_j=\tfrac12(y_{j+1}-y_{-j-1})\qquad(j\geq0).
\]
Define $\lambda_D^\pm(y)=\lambda_D(y^\pm)$ and
\[
  h_D^+(i)=h_D(\abs i),\qquad
  h_D^-(i)=\sgn(i)\,h_D(\abs i-1)\ \ (i\ne0),\qquad h_D^-(0)=0 .
\]
A sequence is the sum of its even and odd parts, and these are given by
$y^+$ and $y^-$. So Lemma~\ref{lem:haar} says that the pairs
$(h_D^\pm,\lambda_D^\pm)$ form an Auerbach basis of $c_0(\mathbb Z)$. We
write them as $(h_a,\lambda_a)$, $a\in A$. By (b), and since $\lambda_D$ kills
constants,
\begin{equation}\label{eq:kill}
  \lambda_a\bigl((g(s_i))_{i\in\mathbb Z}\bigr)=0
  \qquad\text{for all }g\in V,\ a\in A.
\end{equation}

For $c\in c_0(\mathbb Z)$ let $Tc\in X$ be the function which vanishes at $0$
and $1$ and satisfies
\[
  (Tc)\circ\alpha_k=c_k+(c_{k+1}-c_k)\theta\in V\qquad(k\in\mathbb Z).
\]
It is continuous because $c_k\to0$ as $k\to\pm\infty$. Since
$(Tc)(s_k)=c_k$ and $0\leq\theta\leq1$, the map $T\colon c_0(\mathbb Z)\to X$
is a linear isometry.

\subsection*{Every scale}
For a finite word $w=k_1\cdots k_n$ of integers put
$\alpha_w=\alpha_{k_1}\circ\cdots\circ\alpha_{k_n}$ and
$I_w=\alpha_w([0,1])$. The empty word gives $[0,1]$. The intervals with
$\abs w=n$ have disjoint interiors and length at most $4^{-n}$. For each word
$w$ and each $a\in A$ let
\[
  u_{w,a}=(Th_a)\circ\alpha_w^{-1}\ \text{ on }I_w,\quad
  u_{w,a}=0\ \text{ elsewhere},\qquad
  \mu_{w,a}(f)=\lambda_a\bigl((f(\alpha_w(s_i)))_{i\in\mathbb Z}\bigr).
\]
To these we add the two pairs
\[
  \bigl(1,\ \tfrac12(\delta_0+\delta_1)\bigr),\qquad
  \bigl(1-2\theta,\ \tfrac12(\delta_0-\delta_1)\bigr).
\]

\section{Proof of the theorem}

\noindent\emph{Biorthogonality and norms.}
The two additional pairs are biorthogonal, and their functionals kill every
$u_{w,a}$ because $u_{w,a}(0)=u_{w,a}(1)=0$. Conversely $\mu_{w,a}$ kills $1$
and $1-2\theta$ by (a) and \eqref{eq:kill}. Now consider
$\mu_{w,a}(u_{v,b})$.
\begin{itemize}
\item If $v=w$, it is $\lambda_a(h_b)=\delta_{ab}$.
\item If $w=vkw'$ for some $k\in\mathbb Z$, then
$u_{v,b}\circ\alpha_w=(Th_b)\circ\alpha_k\circ\alpha_{w'}\in V$ by (a), and we
get zero by \eqref{eq:kill}.
\item Otherwise none of the points $\alpha_w(s_i)$ lies in the interior of
$I_v$, so $u_{v,b}$ vanishes at all of them.
\end{itemize}
All vectors and functionals have norm at most one, and
$1=\mu(u)\leq\norm\mu\norm u$ for each pair. So all norms are one.

\smallskip
\noindent\emph{An expansion.}
Fix $f\in X$. Let $f_0=f(0)+(f(1)-f(0))\theta$ and
\[
  f_{n+1}=f_n+\sum_{\abs w=n}(Tc^w)\circ\alpha_w^{-1},\qquad
  c^w_i=(f-f_n)(\alpha_w(s_i)),
\]
where each summand is extended by zero. We claim that for $\abs w=n$
\begin{equation}\label{eq:claim}
  f_n\circ\alpha_w\in V\quad\text{and}\quad
  f_n=f\text{ at both endpoints of }I_w .
\end{equation}
This is clear for $n=0$. Suppose it holds for $n$. Then $f_n$ stays between
the endpoint values of $f$ on $I_w$. Hence $c^w\in c_0(\mathbb Z)$ and
$\norm{c^w}_\infty\leq\osc_{I_w}f$. Only finitely many $I_w$ with $\abs w=n$
are longer than any given $\delta>0$, so the sum converges uniformly. On
$I_{wk}$ we have
\[
  f_{n+1}\circ\alpha_{wk}
  =(f_n\circ\alpha_w)\circ\alpha_k+(Tc^w)\circ\alpha_k\in V,
\]
and $f_{n+1}(\alpha_w(s_i))=f_n(\alpha_w(s_i))+c^w_i=f(\alpha_w(s_i))$. This
proves \eqref{eq:claim} for $n+1$.

If a point lies in no $I_w$ with $\abs w=n$, it is an endpoint of an earlier
interval. There $f_n=f$, because later summands vanish at it. Together with
\eqref{eq:claim} this gives
\[
  \norm{f-f_n}_\infty\leq\sup_{\abs w=n}\osc_{I_w}f\longrightarrow0 .
\]

\smallskip
\noindent\emph{Completeness.}
Let $H$ be the closed span of our vectors. Then $f_0\in V\subseteq H$. Since $T$
is an isometry and the $h_a$ span a dense subspace of $c_0(\mathbb Z)$, every
summand in $f_{n+1}-f_n$ lies in $H$. Hence $f_n\in H$ for all $n$, and
$f=\lim f_n\in H$.

\smallskip
\noindent\emph{Totality.}
Suppose that all our functionals kill $f$. Then $f(0)=f(1)=0$, so $f_0=0$. By
\eqref{eq:claim} and \eqref{eq:kill} we have
$\lambda_a(c^w)=\mu_{w,a}(f)=0$ for all $w$ and $a$, and hence $c^w=0$. So
$f_n=0$ for all $n$, and $f=\lim f_n=0$. \qed

\subsection*{Verification in Lean}
The theorem has been checked in Lean~4.33.1 with Mathlib, including the
statement on point evaluations. The formal proof uses the same points $s_i$,
the same function $\theta$ and the same system, up to the signs of the pairs
built from odd sequences. It proves totality and completeness by induction on
the scale instead of writing down the $f_n$. It uses only the standard axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
The code is available on
\href{https://prove2.me/theorems/14fc90ef-780f-5efb-a2e3-c03565730838}{Prove2Me}
under the name
\begin{center}
\texttt{auerbach\_basis\_continuousMap\_unitInterval}.
\end{center}

\subsection*{Acknowledgements}
AI tools assisted in finding the construction, in the development of the
Lean~4 formalisation and in the preparation of this manuscript.


\begin{thebibliography}{9}
\raggedright
\bibitem{bogucki} R.~Bogucki, \emph{On explicit constructions of Auerbach bases in separable Banach spaces}, \href{https://arxiv.org/abs/1308.4429}{arXiv:1308.4429} (2013).
\bibitem{preprint} M.~Cucimacra, \emph{Separable Banach spaces with no Auerbach basis}, preprint, \href{https://hexagonmath.org/abs/2612.04113v1}{hexagon:2612.04113v1} (2026).
\bibitem{gmz} A.~J.~Guirao, V.~Montesinos, and V.~Zizler, \emph{Open Problems in the Geometry and Analysis of Banach Spaces}, Springer, Cham, 2016. \href{https://doi.org/10.1007/978-3-319-33572-8}{doi:10.1007/978-3-319-33572-8}.
\bibitem{pelczynski} A.~Pe\l czy\'nski, \emph{All separable Banach spaces admit for every $\varepsilon>0$ fundamental total and bounded by $1+\varepsilon$ biorthogonal sequences}, Studia Math. \textbf{55} (1976), 295--304.
\bibitem{tselishchev} A.~Tselishchev, \emph{Almost Auerbach, Markushevich and Schauder bases in Hilbert and Banach spaces}, J. Funct. Anal. \textbf{289} (2025), Paper No.~110895; \href{https://arxiv.org/abs/2406.16467}{arXiv:2406.16467}.
\end{thebibliography}
\end{document}